\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=1.02in,top=1.04in,bottom=1.06in]{geometry}
\usepackage{amsmath,amssymb,mathtools,mathpazo,booktabs,array,tabularx}
\usepackage[scaled=.92]{helvet}
\usepackage{microtype,xcolor,titlesec,enumitem,hyperref}
\definecolor{ink}{HTML}{152E43}
\definecolor{accent}{HTML}{006961}
\hypersetup{colorlinks=true,urlcolor=accent,linkcolor=ink,citecolor=accent,
pdfauthor={Joshua Nunley},pdftitle={Approximating classical and quantum zero-error capacity at every block length}}
\setlist{nosep,leftmargin=1.5em}
\titleformat{\section}{\large\sffamily\bfseries\color{ink}}{\thesection}{.65em}{}
\titlespacing*{\section}{0pt}{10pt}{3pt}
\newcommand{\C}{\mathbb C}

\newcommand{\repo}{https://github.com/joshnunley/zero-error-capacity}
\newcommand{\barline}{\par\noindent{\color{accent}\rule{\linewidth}{.6pt}}\par}
\newcommand{\axref}[2]{\href{https://arxiv.org/abs/#1}{#2}}
\newcommand{\lab}[1]{{\small\sffamily\bfseries\color{accent}#1}}
\begin{document}
{\LARGE\sffamily\bfseries\color{ink} Approximating classical and quantum\\[3pt]
zero-error capacity at every block length\par}
\vspace{5pt}
{\large Joshua Nunley}\quad{\small\sffamily\color{accent} December 2026 \quad / \quad v0.1.0}
\barline
\textbf{Abstract.} For every fixed $0<\epsilon<1$, it is NP-hard to distinguish a quantum channel that perfectly transmits a $K$-dimensional quantum system in one use, with $K\ge D^{1-\epsilon}$ for input dimension $D$, from one that cannot transmit even a classical bit perfectly in any finite number of parallel uses. Inputs may be entangled across uses. No entanglement is shared with the receiver. On the constructed channels the classical and quantum zero-error code sizes at length $r$ are both $K^r$ or both one. For either capacity, no polynomial-time estimate can improve the trivial additive error of $\tfrac12\log_2 D$ by any fixed factor unless P equals NP. Each rational Kraus matrix has at most one nonzero per column and four per row. The reduction encodes satisfiability by pairs of linear forms. Two placements of a logical register turn the forms into rank-one tests whose detection property persists under tensor powers. We give Lean proofs from signed 3-SAT through the exact code sizes and approximation threshold, with a separate bit-complexity analysis.

\section{The gap}
For a channel $\Phi$, let $M_r$ count the largest number of classical messages that can be transmitted perfectly using $r$ parallel copies. Let $Q_r$ denote the largest dimension of a perfectly correctable quantum system. Write $C_0$ and $Q_0$ for the suprema over $r\ge1$ of $\log_2 M_r/r$ and $\log_2 Q_r/r$, respectively. Here the subscript zero on capacities refers to error, not to a number of uses.

\textbf{Theorem 1.} For each fixed integer $t\ge1$, a deterministic polynomial-time map from signed three-literal SAT produces a rational Kraus list and integers $1<K\le D$ with $D^t\le K^{t+1}$. The input has dimension $D$. For the \emph{same} channel at every positive length,
\[
\begin{array}{lccc}
\toprule
 & M_r & Q_r & C_0=Q_0\\
\midrule
\text{Satisfiable} & K^r & K^r & \log_2 K\\
\text{Unsatisfiable} & 1 & 1 & 0\\
\bottomrule
\end{array}
\]
Here $K$ is a power of two. The comparison is with the input dimension. The output can be larger. We allow arbitrary joint states across uses and joint decoding, without feedback. No positive error tolerance is claimed.

\textbf{Corollary 2.} An additive estimate within $b\log_2 D$, for any fixed $0\le b<1/2$, is NP-hard for either capacity or either normalized block value. The midpoint of $[0,\log_2 D]$ gives error at most $\tfrac12\log_2 D$.

\barline
{\small\textbf{AI disclosure.} OpenAI Codex contributed substantially to the mathematics, Lean development, software, manuscript and review. The \href{\repo}{repository} documents the division of work and verification scope. Independent human verification is outstanding.\par}

\clearpage
\section{Prior work and the code criteria}

Beigi and Shor \cite{BS} formulated the quantum clique problem. Delsol, Fawzi, Kochanowski and Ramachandran \cite[Theorem 3]{DFKR} already established NP-hardness of deciding whether a bit can be sent perfectly in one use, with an inverse-polynomial separation in trace-norm contraction. Our theorem gives a different gap. In the positive case one use carries nearly the entire input logarithm as quantum information. In the negative case the obstruction holds at every length. We obtain no comparable robustness in trace norm.

One-shot approximation alone also follows from graph hardness. For a graph on $D$ vertices make Kraus products span the identity and the matrix units for both orientations of each edge. For each edge $uv$ use two coordinate isometries in a private summand, overlapping only in column $u$ of the first and $v$ of the second. Pad with disjoint isometries to a positive square count and normalize equally. An independent set gives a quantum code by (2). Conversely the orthogonal classical codewords have a nonzero maximal minor, so a determinant term picks distinct support vertices. Equation (1) makes them independent. Hence $M_1=Q_1=\alpha(G)$. A two-sided $b\log_2 D$ estimate yields a factor $D^{2b}$ estimate from below by shifting down before exponentiating. Apply Zuckerman's clique hardness \cite{Z} to complements, allowing slack in the exponent for rounding.

Gaubert and Qu \cite[Theorem 4.1]{GQ} reduce 3-SAT to bilinear feasibility for rational Kraus operators. Here the tests factor, and are realized by \emph{cross products} of Kraus maps. Superactivation \cite{CCH} makes the passage to arbitrary lengths significant. We use a known tensor stability principle \cite[Corollaries 3.4--3.5]{DMR}, \cite[Lemma 8]{SS}. For other models see \cite{BMZ} on restricted entanglement assistance and \cite{Wang} on vanishing error.

\lab{Channel conventions.} All vector spaces are finite-dimensional over $\C$. A list $(E_a)$ acts by $\rho\mapsto\sum_a E_a\rho E_a^*$, with $\sum_a E_a^* E_a=I$. This represents a completely positive trace-preserving map. Each parallel use tensors the list, with all tuples of labels allowed. Two nonzero input vectors $x,y$ can be distinguished perfectly after normalization if and only if
\[
                   \langle E_a x,E_b y\rangle=0\qquad\text{for every }a,b.       \tag{1}
\]
Indeed the respective output supports are the spans of these vectors. Perfect discrimination means orthogonal supports. For a distinguishing measurement each effect acts as identity on its own support and as zero on the others, by positivity of the effect and its complement. Orthogonal supports conversely give a projective measurement. Mixed encodings cannot improve the maximum because one may select any nonzero pure component of each message. This is the usual noncommutative graph criterion \cite{DSW}.

\lab{Quantum codes.} Take orthogonal vectors $x_i$ of equal nonzero norm. The Knill--Laflamme criterion \cite{KL} requires scalars $c_{ab}$ independent of the logical indices with
\[
            \langle E_a x_i,E_b x_j\rangle=\delta_{ij}c_{ab}.                    \tag{2}
\]
Dividing all vectors by their common norm only rescales $c$. Thus $Q_r\le M_r$. We also give an explicit decoder, so the lower bound needs no general recovery theorem. The upper bound applies even to an arbitrary exact quantum encoder, since it could send its basis states.

\clearpage
\section{Sparse tests for satisfiability}

We reduce directly from the standard NP-complete problem 3-SAT \cite{GJ}. Renumber the variables that appear, so a formula with $m$ clauses has $n\le3m$ variables even if the original names were large. Repeating a literal permits clauses of width one or two.

\lab{Exactly one true occurrence.} For clarity we give the full elementary conversion. Write $[a,b,c]$ for a requirement that exactly one of three Boolean occurrences be true. Introduce bits $f,g$ and impose $[f,f,g]$, forcing $f=0$. For each variable introduce a positive and negative name $x^+,x^-$ with $[x^+,x^-,f]$. Each original clause with literals $\ell_1,\ell_2,\ell_3$ gets six private names $s_i,h_i$ and four tests
\[
              [s_1,s_2,s_3],\qquad [s_i,\overline{\ell_i},h_i]\quad(1\le i\le3).
\]
Here $\overline{\ell_i}$ denotes the name opposite to the literal. The unique selected position must be true. Conversely choose a true position and fill the slack bits. This gives $1+n+4m$ positive clauses. Repeated clauses can be discarded.

\lab{Product tests.} Let $V$ be the number of names and $C$ the number of distinct clauses. In two copies $A,B$ of $\C^{V+1}$ use a separate coordinate $0$ in addition to the $V$ names. For $a\in A,b\in B$ impose vanishing of the following products of linear forms $p_j^*a$ and $q_j^*b$.
\[
\begin{array}{lll}
\toprule
\text{Indices} & p_j^*a & q_j^*b\\
\midrule
i & a_i & b_i-b_0\\
i & a_i-a_0 & b_i\\
i,l\ \text{ordered} & a_i-a_l & b_i+b_l-b_0\\
{[i,l,k]} & a_i+a_l+a_k-a_0 & b_0\\
\bottomrule
\end{array}                                                               \tag{3}
\]
\textbf{Lemma 3.} Nonzero $a,b$ simultaneously passing (3) exist exactly for a satisfiable formula.

\textit{Proof.} A satisfying assignment works in both vectors, with both extra coordinates one. For the reverse implication suppose $a_0=0$ and take $a_i\ne0$. The first two tests give $b_i=b_0=0$. Take $b_l\ne0$. Then $a_l=0$ and the pair test gives $a_i b_l=0$, a contradiction. If $b_0=0$ now, any $b_l\ne0$ forces $a_l=a_0\ne0$ and then $b_l=b_0$, also impossible.

With both extra coordinates nonzero, scale each to one. The first two tests force $(a_i,b_i)$ to be $(0,0)$ or $(1,1)$, and the last tests give the required exactly-one equations. \hfill$\square$

The third row excludes spurious disjoint supports when both extra coordinates vanish. In matrix language (3) asks whether the kernel of $M\mapsto(p_j^*M q_j)_j$ contains a rank-one matrix. The coefficients are real. This motivates the link with \cite{Nunley}, but no passage from finite-field hardness to $\C$ is needed.

\clearpage
\section{A channel with two placements}

Put $\mathcal R=A\otimes B$, $R=\dim\mathcal R=(V+1)^2$ and $P=\C^K$. We first allow any $K\ge2$. Each test $j$ gives flags $\tau=(j,b,a)$ indexed by every coordinate $b$ of $B$ and $a$ of $A$. Use rows on $\mathcal R$
\[
           u_\tau^*=p_j^*\otimes e_b^*,\qquad v_\tau^*=e_a^*\otimes q_j^* .
\]
The input is $P\otimes\mathcal R$. The output has a default summand $P$ and a separate summand $P\otimes P$ for each $\tau$. Orthogonal summands identify the flag. No register tells the receiver which placement was used.

A label $s=(\tau,i,z)$ contains a pad $1\le i\le K$ and a bit $z$. Let $d_s=u_\tau$ for $z=1$ and $d_s=v_\tau$ for $z=0$. Define the two embeddings
\[
        J_{i,1}x=x\otimes e_i,\qquad J_{i,0}x=e_i\otimes x,\qquad
        W=\sum_s\|d_s\|^2 .
\]
Write $B(d)=I_P\otimes d^*$. All entries below are real. Each map occupies only its indicated summand. Divide \emph{every} map by $1+W$ to obtain the Kraus list.

\begin{center}
\renewcommand{\arraystretch}{1.28}
\begin{tabular}{@{}lll@{}}
\toprule
Index and multiplicity & Map before division & Summand\\
\midrule
$s=(\tau,i,z)$, twice & $J_{i,z}B(d_s)$ & $\tau$\\
$s$, ordered coordinates $h,l$ & $B(d_{s,l} e_h-d_{s,h}e_l)$ & default\\
coordinate $h$ & $B(e_h)$ and $W B(e_h)$ & default\\
\bottomrule
\end{tabular}
\end{center}

\textbf{Lemma 4.} The list is trace preserving. Each Kraus matrix has at most four nonzeros in any row and one in any column.

\textit{Proof.} For a real $d$, the sum over all ordered $h,l$ of the outer products of $d_l e_h-d_h e_l$ is $2\|d\|^2I-2dd^*$. The two copies in the first row contribute $2I_P\otimes d_sd_s^*$ since the placements are isometries. Summing the first two rows gives $2W I$. The last row adds $(1+W^2)I$. Division by $(1+W)^2$ in the Gram sum gives the identity. Sparsity follows directly from (3), the support of the two-coordinate differences, and the coordinate embeddings. \hfill$\square$

\lab{Decoding.} For a satisfying pair in Lemma 3 take $w$ proportional to $a\otimes b$ with $\|w\|=1$. Encode $x\mapsto x\otimes w$. At each flag at least one of $u_\tau^*w,v_\tau^*w$ vanishes. Keep the first register if the second placement vanishes, and the second otherwise. All choices are fixed across the code. On the default block keep $P$ unchanged. Each composite Kraus map after tracing out the pad is a scalar multiple of the identity. Their squared moduli sum to one. The recovered channel is the identity even on a system entangled with a reference. Tensoring gives $Q_r\ge K^r$.

\clearpage
\section{Why no block length can rescue a negative instance}

For a Kraus list $(E_a)$, condition (1) requires every matrix element $x^*E_a^*E_b y$ to vanish. Cross products in the same flag already supply enough information. Indeed $J_{i,1}^*J_{l,0}=e_l e_i^*$, so these products include, up to a common nonzero scalar,
\[
       (e_l e_i^*)\otimes u_\tau v_\tau^*
       =(e_l\otimes u_\tau)(e_i\otimes v_\tau)^*                 \tag{4}
\]
for every $l,i,\tau$. This is where the pad labels must be independent for the two Kraus operators.

\textbf{Lemma 5.} On an unsatisfiable instance, any two nonzero input vectors $x,y$ have a nonzero matrix element for some member of (4).

\textit{Proof.} Choose a nonzero component of $x$ on logical coordinate $l$ and one of $y$ on coordinate $i$. Regard these components as arrays with rows in $A$ and columns in $B$. Take a nonzero column $b$ of the first array and a nonzero row $a$ of the second. By Lemma 3 there is a common test $j$ whose two factors are nonzero on the respective vectors. For $\tau=(j,b,a)$ the corresponding matrix element is the conjugate of the first evaluation times the second. \hfill$\square$

\textbf{Lemma 6.} Suppose a family of rank-one matrices detects every pair of nonzero vectors in this sense. Its $r$-fold products do the same for every $r\ge1$.

\textit{Proof.} For two nonzero vectors on $r$ inputs, take one nonzero first-factor slice of each, fixing the other indices in possibly different ways. Choose a generator $uv^*$ detecting these two slices. Contract the original vectors by $u^*$ and $v^*$ respectively in the first factor. Both residual vectors are nonzero, as their chosen coordinates witness. Apply induction to these residual vectors. The resulting product has nonzero matrix element on the original pair. \hfill$\square$

Discard zero members of (4), which cannot detect any pair. Products of the remaining members come from products of Kraus maps. Lemmas 5 and 6 contradict (1) for every two nonzero vectors on the full input space of any positive length. The inputs may be entangled across uses. Thus $M_r=Q_r=1$.

\lab{The universal upper bound within the construction.} Retain just the default maps $B(e_h)/(1+W)$. At length $r$ their products read all slices on the auxiliary coordinates. Every nonzero input has a nonzero such slice. For a perfectly distinguishable family choose one per message. Equation (1) makes the chosen slices mutually orthogonal in $P^{\otimes r}$. Thus $M_r\le K^r$, completing the positive case.

The Lean tensor argument proves a slightly more general linear algebra statement. If product probes detect all nonzero matrices of rank below $s$, their tensor products retain this property. Contracting one factor is left and right multiplication, which cannot raise rank. Induct on the remaining factors and then inspect each one-factor submatrix. The application uses $s=2$.

\clearpage
\section{Size and the additive threshold}

Let $w=\lfloor\log_2 R\rfloor+1$ and $K=2^{tw}$. The input dimension is $D=KR$. Since $R<2^w\le2R$, we have
\[
        K\le (2R)^t,\qquad D^t\le K^{t+1},\qquad
        \frac{t}{t+1}\log_2 D\le \log_2 K=tw .                       \tag{5}
\]
For the stated exponent choose $1/(t+1)\le\epsilon$.

\lab{Explicit output.} The number of flags is $F=(2V+V^2+C)R$, and the number of labels $s$ is $L=2FK$. The output dimension and number of matrices are
\[
                K+F K^2,\qquad 2L+L R^2+2R .
\]
There are at most $2+2n+6m$ names. Identifying repeated names and repeated clauses uses ordinary equality of bounded integer tuples. One may sort and index both lists lexicographically. With $t$ fixed the three ranges of the dense matrix description are polynomial in the input length. Each coefficient in (3) is an integer of absolute value at most four. Consequently $W$ is an integer with $0\le W\le16LR$. A common denominator $1+W$ and numerators of absolute value at most $W+8$ suffice. The sums, index tests and products above take polynomial bit time, even if the printer writes each zero explicitly. This proves Theorem 1.

\lab{Proof of Corollary 2.} Fix $0\le b<1/2$ and choose a positive integer $t$ with $2b<t/(t+1)$. Any rational estimate $z$ within $b\log_2D$ of the requested value satisfies
\[
                     \text{formula satisfiable}\quad\Longleftrightarrow\quad
                     2z>tw .
\]
In the negative case the estimate is at most $b\log_2 D<tw/2$. In the positive case it is at least $tw-b\log_2D>tw/2$. This uses exact integer comparisons after clearing the denominator. The same argument applies to the logarithm of each block optimum divided by its length, since these normalized values are constant in $r$.

Conversely for \emph{any} channel with input dimension $D$, summing (1) over equal Kraus indices and using trace preservation shows the original messages are orthogonal. Thus $1\le Q_r\le M_r\le D^r$. The midpoint $\tfrac12\log_2D$ gives the claimed upper bound as a real expression. If outputs must be rational, the threshold coefficient is an infimum. For any fixed $\eta>0$ and $D\ge2$, output $\lfloor\log_2(D^N)\rfloor/(2N)$ with a fixed integer $N>1/(2\eta)$. Its error is at most $(1/2+\eta)\log_2D$. For $D=1$ output zero. \hfill$\square$

\lab{Scope.} At positive error the condition of a nonzero overlap alone is insufficient. The result concerns unassisted exact communication. It gives no assertion for the ordinary vanishing-error capacities.

\clearpage
\section{Formal verification and dependencies}

The \href{\repo/tree/v0.1.0}{versioned repository} uses Lean 4.33.1 with Mathlib. The formal input is a finite array of signed literals. The output is the full indexed list of rational matrix entries cast to $\C$. The following declarations give entry points for inspection.

\begin{center}
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\linewidth}{@{}lX@{}}
\toprule
Declaration & Statement checked in Lean\\
\midrule
\texttt{Three.correct}, \texttt{BitTests.sparse} & Signed clauses to positive triples and product tests.\\
\texttt{Gap.actual}, \texttt{PrintChannel.numbers} & Trace preservation, input dimension and integer bounds.\\
\texttt{PrintChannel.rows}, \texttt{.columns} & Per-row and per-column sparsity.\\
\texttt{PrintChannel.solution} & An output basis permutation exposing the logical state with independent auxiliary amplitudes.\\
\texttt{Gap.blocks}, \texttt{Gap.rate} & Exact optima at every length and the two capacities.\\
\texttt{Gap.block\_rate}, \texttt{Gap.threshold} & Equality of the normalized values and the rational comparison for any coefficient below one half.\\
\texttt{ZC.midpoint} & Universal real midpoint error bound.\\
\bottomrule
\end{tabularx}
\end{center}

The formalization takes Kraus lists with the trace identity as its channel model and uses (1) and (2) as the definitions of the two kinds of codes. Length index $j$ means $j+1$ physical uses. The model permits the empty code, with Lean's $\log 0=0$ convention, which does not affect a maximum because a singleton is achievable. The standard operational interpretations, the source NP-hardness theorem, and the bit-time analysis are supplied separately. The development does not formalize a Turing machine or a general equivalence between channel representations. See \href{\repo/blob/v0.1.0/VERIFY.md}{the verification guide}.

\begingroup
\fontsize{9.4}{10.7}\selectfont
\setlength{\parskip}{0pt}
\renewcommand{\refname}{References}

\endgroup
\end{document}